\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\ifdefined\newcounteralias
  \newcommand{\sharedtheorem}[2]{\newtheorem{#1}[theorem]{#2}}
\else
  \usepackage{aliascnt}
  \newcommand{\sharedtheorem}[2]{%
    \newaliascnt{#1}{theorem}%
    \newtheorem{#1}[#1]{#2}%
    \aliascntresetthe{#1}}
\fi
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage[ruled,vlined,linesnumbered]{algorithm2e}
\DontPrintSemicolon
\SetAlFnt{\small}
\SetAlCapFnt{\small}
\SetAlCapNameFnt{\small\normalfont}
\SetArgSty{textnormal}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
            bookmarksdepth=2,pdfdisplaydoctitle=true]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\hypersetup{
 pdftitle={Breaking the 2\textasciicircum n Barrier for the Closest Vector Problem},
 pdfauthor={Yiming Gao, Honggang Hu},
 pdfsubject={Exact Euclidean closest vectors on arbitrary lattices}
}

\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{algocf}{Algorithm}{Algorithms}
\Crefname{algocf}{Algorithm}{Algorithms}

\makeatletter
\AtBeginDocument{%
  \ifx\@author\@empty\ifx\@date\@empty
    \renewcommand{\@maketitle}{%
      \newpage\null\vskip 2em%
      \begin{center}%
        \let\footnote\thanks
        {\LARGE \@title\par}%
      \end{center}%
      \par\vskip 1.5em}%
  \fi\fi}
\makeatother

\colorlet{figink}{black!85}
\colorlet{figaccent}{teal!75!black}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\V}{\mathcal V}
\newcommand{\N}{\mathcal N}
\newcommand{\bits}{\mathcal B}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\lesssimstar}{\mathrel{\lesssim^{\smash{*}}}}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spanR}{span}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{doi:#1}}

\allowdisplaybreaks

\title{Breaking the $2^n$ Barrier for the Closest Vector Problem}
\author{
Yiming Gao\textsuperscript{1} \quad
Honggang Hu\textsuperscript{1,2}\\[0.8em]
\small \textsuperscript{1}School of Cyber Science and Technology,
University of Science and Technology of China\\
\small \texttt{qw1234567@mail.ustc.edu.cn}\\[0.3em]
\small \textsuperscript{2}Hefei National Laboratory, Hefei, China\\
\small \texttt{hghu2005@ustc.edu.cn}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a classical randomized algorithm for the exact Euclidean closest
vector problem on arbitrary lattices of rank $n$. For an absolute
$\varepsilon>0$ it uses $2^{(1-\varepsilon)n+o(n)}$ time and space, up to
polynomial factors in the input length.

Fix a shortest point in the translate
$L-t$ of the input lattice by the negative target. If the near-minima occupy
few classes modulo $2L$, we can reach a neighborhood of this point by
averaging Gaussian samples and then correct the error exactly. Otherwise
each occupied class supplies a different way to write the same point as a
midpoint plus a half-difference. The two components range over short lists,
but the product of their sizes can still be $2^n$. We split one component
again. A geometric bound on the number of new combinations created by
the second split lets us use a truly subcubic algorithm for weighted triangles
on blocks large enough to save an exponential factor.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Given a basis of a rank-$n$ lattice $L\subseteq\R^m$ and a target
$t\in\R^m$, the exact Euclidean closest vector problem (CVP) asks for
a point $v\in L$ minimizing $\norm{v-t}_2$. In 2015, discrete Gaussian
sampling gave $2^{n+o(n)}$-time algorithms for both the shortest vector
problem (SVP) and CVP~\cite{ADRS,ADS}.

Several algorithms have since beaten $2^n$ for SVP. In one line of
work, the analysis focuses on a fixed shortest nonzero vector $x$.
Gao, Feng and Hu looked for $x$ first among Gaussian samples from a random
superlattice~\cite{GFHa}, then among their differences~\cite{GFHb},
obtaining time exponents $0.7314$ and $0.5596$, respectively.
Gao, Han and Hu~\cite{GDD} used Gaussian difference dynamics to track
multiplicities and correlations under repeated differencing, bringing
the exponent to $0.4130$.

For CVP with arbitrary targets, the $2^n$ barrier has persisted.
Consider how many solutions a list might have to cover. Distinct
shortest nonzero vectors make angles of at least $60^\circ$, since
their difference is at least as long as either. The Kabatiansky--Levenshtein
bound~\cite{KL} thus gives at most $2^{0.401n+o(n)}$ such vectors
(see also~\cite[Lemma~A.1]{GFHa}). Distinct closest points must differ
modulo $2L$, since otherwise their midpoint would be closer. The
resulting bound of $2^n$ is sharp.

The lattice $\Z^n$ has just $2n$ shortest nonzero vectors, but all
$2^n$ corners of the unit cube are closest to its center. Rounding
solves this instance, yet a random list containing each corner with
probability at least $p$ has expected size at least $p2^n$. CVP asks
for just one. Each parity class of near-minima gives us a different
way to represent that one point.

\begin{theorem}[Exact Euclidean CVP]\label{thm:main}
Given a full-column-rank matrix $B\in\Q^{m\times n}$ and a target
$t\in\Q^m$ of total bit length $\bits$, a classical randomized algorithm
finds a vector $z\in\Z^n$ minimizing $\norm{Bz-t}_2$ with probability
at least $2/3$. For some absolute constant $\varepsilon>0$, its time
and bit space on every execution are at most
\[
                    2^{(1-\varepsilon)n+o(n)}\poly(\bits).
\]
\end{theorem}

There is no restriction on the target distance or on the solution
coefficients. We use SVP to prepare a basis and a shared set of short moves.
Zero-Weight Triangle lets us search many decompositions at once.
Any fixed exponent savings for both problems suffice.\footnote{A Lean~4 version of \cref{thm:transfer} will be posted at
\url{https://github.com/Gym0000/Exact-CVP-Lean}.}

\Needspace{15\baselineskip}
\begin{theorem}[Transfer]\label{thm:transfer}
Let $0\le\rho<1$ and $\delta>0$. Suppose we have the following classical
randomized algorithms, each with error at most $1/3$ on every valid input.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,nosep]
\item \textup{Exact Euclidean SVP.} Given a $b_{\rm in}$-bit rational basis of rank $m\ge1$,
find a shortest nonzero vector in time $2^{\rho m+o(m)}\poly(b_{\rm in})$.
On success, return its reduced rational coordinates in binary.
\item \textup{Zero-Weight Triangle.} Given a complete tripartite graph
with $P$ vertices in each part and polynomially bounded integer edge weights,
decide in time $O(P^{3-\delta})$ whether the graph contains a triangle
of weight zero.
\end{enumerate}
These algorithms yield the guarantee of \cref{thm:main} with
\[
                  \varepsilon=\Omega\bigl(\min\{1-\rho,\delta\}\bigr).
\]
\end{theorem}

The breakthroughs in lattice algorithms and fine-grained complexity
that brought SVP~below~$2^n$ and Zero-Weight Triangle below~$n^3$
now combine to break the $2^n$ barrier for exact CVP.

\Cref{thm:main} follows from the SVP algorithm of Gao, Han and Hu~\cite{GDD}
and the Zero-Weight Triangle algorithm of Alman and Vassilevska
Williams~\cite{AVW}.

We use~\cite{GDD} because it also provides the centered Gaussian sampler
needed in preprocessing. \Cref{sec:parameters} shows how to obtain the
required sampling guarantee from any SVP algorithm satisfying~(i).
With the same triangle algorithm, even $\rho=0.99$ preserves the
explicit saving in the CVP exponent.

The truly subcubic Exact Triangle algorithm in~\cite{AVW} also underlies
the breakthroughs for 3SUM and all-pairs shortest paths.
\Cref{sec:block} shows how to use this bounded-weight decision algorithm
to find a minimum-weight triangle for arbitrary integer weights.

We use worst-case running times in the word RAM model of
\cref{sec:preliminaries} (see \cref{sec:parameters} for the explicit
constant and an expected-time variant).

\paragraph{Relation to earlier work.}
Other approaches to SVP use midpoint Hessians~\cite{Hha}, $q$-ary coset
difference trees~\cite{HhaTree} and chains of superlattices~\cite{HKKL}.

For CVP, Micciancio and Voulgaris~\cite{MV} gave a deterministic
$\widetilde O(4^n)$-time algorithm based on Voronoi cells. Aggarwal and
Stephens-Davidowitz~\cite{AS} simplified Gaussian averaging.
Eisenbrand and Venzin~\cite{EV} obtain a constant-factor approximation in
time $2^{(0.802+\delta)n}$ for every fixed $\delta>0$. For any fixed rational
$0\le c<1.4697$, Kim~\cite[Theorem~6.4]{Kim} solves exact CVP in sub-$2^n$
time when the distance to the lattice is at most $c$ times the shortest
nonzero lattice length.
For binary coefficients and integer inputs of magnitude $2^{o(n)}$,
Abboud and Kumar~\cite{AK} beat $2^n$ by splitting the coefficients into
three groups and reducing to weighted triangle search, following
Williams~\cite{Wil}. In general CVP even one coefficient can have an
enormous range. We obtain three lists from other points near the target.

\subsection{Technical Overview}\label{sec:overview}

Let $L=B\Z^n$ and project $t$ onto its span. Among the \emph{residuals}
in $C=L-t$ fix a shortest one $x$ for the analysis. Put $D=\norm{x}^2$. For a tolerance $R\ge0$ let
\[
 K_C(R)=\#\{\text{classes modulo }2L\text{ containing some }y\in C
                         \text{ with }\norm y^2\le D+R\}.
\]
A short lattice direction can produce many points but few classes. At target
zero in $\delta\Z\oplus\Z^{n-1}$, for fixed $0<R<1$ the number of points
in the ball tends to infinity as $\delta\to0$, yet they meet just two classes
for small $\delta$. At the center of the unit cube, already $K_C(0)=2^n$.

Each class contributes at most one unit to a suitably normalized Gaussian
mass. Each occupied class also supplies a distinct value of $x-y\bmod 2L$.
Thus a small count makes the mass manageable, while a large count gives
many representations of $x$. We try both searches and compare the answers
without knowing $x$ or the count.

\paragraph{What can we afford to list?}
For a width $s>0$, let $\rho_s(y)=\exp(-\pi\norm y^2/s^2)$, with $\rho_s$
on a set denoting the sum of these weights. The quantity governing the
size of our lists is
\[
                           \Phi_s(C)=
          \frac{\rho_s(C)}{\rho_s(x)\rho_s(L)} .
\]
Each translate uses its own shortest point in the denominator. The factor
$\rho_s(x)$ sets the weight of a minimum to one and $\rho_s(L)$ accounts
for copies along short directions. At target zero the ratio is always one.

Suppose we want to save $d$ bits in the exponent. At a suitable width $s$,
if $\Phi_s(C)\le2^a$, our construction has two costs, up to subexponential
and polynomial input factors,
\begin{equation}\label{eq:overview-cost}
 \underbrace{2^{n-d}}_{\text{samples read}}
                 \ +\ \underbrace{2^{a+O(d)}}_{\text{candidates corrected}} .
\end{equation}
At zero tolerance the list contains all shortest residuals. For small
positive tolerance it may be too expensive to include every near-minimum.
Let $\V$ be the closed Voronoi cell of zero. We keep at most one point of
each parity, all within tolerance, and cover every point within tolerance
in $\tfrac32\V$.

Take $b$ to be a small constant fraction of $n$ and put $H=bs^2$. A class with
no point within tolerance $2H$ contributes at most $e^{-\pi b}$, so
\[
                 \Phi_s(C)\le K_C(2H)+2^n e^{-\pi b}.
\]
Thus if $K_C(2H)\le 2^{n-b}/2$, we can take $a=n-b$. With $d$ a sufficiently
small constant fraction of $b$, both terms in \eqref{eq:overview-cost}
are exponentially smaller than $2^n$.

\paragraph{A partner for the closest point.}
Suppose now that more than $2^{n-b}/2$ classes are occupied. For each such
class let $y$ be a shortest point in the class, and put $h=x-y\bmod 2L$.
This gives a representation
\begin{equation}\label{eq:first-split}
 x=\underbrace{\frac{x+y}{2}}_{\displaystyle\in A_h=L+h/2-t}
      +\underbrace{\frac{x-y}{2}}_{\displaystyle\in B_h=L+h/2}
\end{equation}
in which $h$ alone determines both translates. For every $u\in A_h$ and
$v\in B_h$ we have $u\pm v\in C$, hence $\norm u^2+\norm v^2\ge D$.
The two summands in \eqref{eq:first-split} attain at most $D+H$ by the
parallelogram identity. Each is therefore within $H$ of its own minimum
in squared length. Since $x\in\V$ and $y\in2\V$ by their respective
minimality properties, both summands lie in $\tfrac32\V$.

A uniform guess hits one of our labels with probability $\Omega(2^{-b})$.
Can we afford $2^b$ attempts? We would like to take $d$ considerably
\emph{larger} than $b$ in \eqref{eq:overview-cost} for each attempt.
This requires a new, wider Gaussian width $s_+$ and much smaller masses
on the two sides. The geometric estimate that makes this possible is
\[
 \sum_{h\in L/2L}\Phi_{s_+}(A_h)\le3^n,\qquad
 \sum_{h\in L/2L}\Phi_{s_+}(B_h)\le3^n .
\]
For the first bound, collect the points in $\tfrac12 L-t$ modulo
$\tfrac32 L$. There are $3^n$ classes. Two points in one class differ
by $3\ell/2$ for some $\ell\in L$. Moving each toward the other by $\ell$
decreases the sum of squared lengths by $\norm\ell^2$ without changing
either minimum. The resulting factor $\rho_{s_+}(\ell)$ sums over $\ell$
to exactly the normalizer $\rho_{s_+}(L)$. This bounds the contribution
of even the heaviest class by one. The second bound takes $t=0$.

The average on either side is at most $(3/2)^n<2^{0.585n}$.
For $b/n$ sufficiently small, the number of labels with either mass
above $2^{0.59n}$ is negligible compared with $2^{n-b}$. Thus we can
afford the guesses and obtain two lists $U,V$ of size at most $2^{0.60n}$
whose sum contains $x$. If the product of the lengths fits the time
available for one guess, we simply examine every pair.

\paragraph{A partner for one summand.}
To see why the product can be too large, return to the cube. For this
count let $U,V$ consist of all shortest points in the two translates. Fix $h$ and let both corners vary subject to this parity
difference. In the $k$ coordinates where $h$ vanishes, the midpoint has
a choice of signs and the half-difference vanishes. In the other coordinates
their roles are reversed.~Thus
\[
                  |U|=2^k,\qquad |V|=2^{n-k},\qquad |U||V|=2^n .
\]
Even for $k=n/2$ the product is too large. Summing either list size over
$h$ gives exactly $3^n$. Ties are inessential. Changing every target
coordinate to $1/2-\delta$, with $0<\delta<1/4$ and $2n\delta\le H$,
makes the solution unique. The same choices survive within tolerance $H$,
since each coordinate costs at most $2\delta$ extra in squared length and
the components remain in $\tfrac32\V$.

For general lists write $x=p_*+q_*$ with $p_*\in U$ and $q_*\in V$.
Apply \eqref{eq:first-split} again, with a partner $p'\in U$ for $p_*$. Group pairs
$p,p'\in U$ by $i=p-p'\bmod 2L$, and let $W_i$ and $Z_i$ collect the
distinct midpoints and half-differences in group $i$. If $p_*$ participates
in the group then $x\in W_i+Z_i+V$. All half-differences in the group
agree modulo $L$, so exchanging them between pairs keeps the resulting
sum in $C$. On the unperturbed cube, if $j$ of the $k$ free coordinates
change sign in the second split, the number of triples is
\[
              |W_i|\,|Z_i|\,|V|=2^{k-j}\,2^j\,2^{n-k}=2^n .
\]
Why go to three lists if the number of combinations stays the same?
For $w,z,q$ chosen independently from the three lists,
\[
 \norm{w+z+q}^2
  =\big(\norm w^2+2\ip wz\big)+\big(\norm z^2+2\ip zq\big)
                            +\big(\norm q^2+2\ip qw\big).
\]
Each parenthesis is an edge weight. On blocks of $T$ elements per list,
a truly subcubic minimum-weight triangle algorithm replaces $T^3$ work
by $T^{3-\theta}$ for a constant $\theta>0$. We derive the required
algorithm, including a minimizing triple for arbitrary integer weights,
from the polynomial-weight decision result of~\cite{AVW}.

\paragraph{How many triples do we create?}
There are potentially $|U|^2$ pairs in the second split. Since $U$ has
distinct parities, $p_*$ has $|U|$ partners with distinct labels. Sampling
labels at rate about $1/|U|$ by an affine hash thus finds one of them with
constant probability, while examining only $O(|U|)$ pairs in expectation.
Keeping entire groups matters. Fixing one partner in advance would put
each of the resulting pairs in a separate group, leaving no large blocks.

Choosing $w$ and $z$ from different pairs can produce a point $w+z$
outside $U$. Write $u=|U|$, $v=|V|$, $w_i=|W_i|$, and $z_i=|Z_i|$.
On the unperturbed cube,
\[
               \sum_i w_i z_i=u^2,\qquad
               \sum_i(w_i+z_i)=2\cdot3^k .
\]
The first equality holds because every recombination is already present.
For the second, each of the $k$ free coordinates of a sum or a difference
has three choices.

For general lattices, the two sides are nearly orthogonal. For $p\in U$
and $q\in V$, both $\norm{p\pm q}^2$ are at least $D$, and their average
is at most $D+3H$ by the two tolerances. Thus $2|\ip pq|\le3H$.
We can control the two components separately when their sum is fixed
modulo a sublattice. Counting modulo $3L$ bounds the sizes of sumsets and
difference sets. To count recombinations we record both $w+z$ and $w-z$.
They determine $w,z,i$ and remain near-minima. Counting these endpoints
together with $V$ modulo $2L$ gives the squared bound below. With
$F=2^d$ the saving per guess, a suitable choice of the side to split gives
\[
       \sum_i w_i z_i\le(2^nF^2/v)^2,\qquad
       \sum_i(w_i+z_i)\le2\cdot3^{n/2}F\,u/v.
\]
Each group is a rectangle of area $w_i z_i$. Its side lengths control the
extra area needed to pad it to whole blocks. We select a fraction $O(1/u)$
of the groups in expectation, then combine each rectangle with $v$ points.
For $uv>2^n/F$ this bounds the expected work on blocks, up to lower-order factors,~by
\[
                2^n F^5 T^{-\theta}+3^{n/2}F T^2 .
\]
Since $\sqrt3<2$, we can take $T$ exponential in $n$ and still afford
the second term. We then choose $d/n$ small enough for the triangle
saving to absorb the powers of $F$ in the first term.

\paragraph{Saving samples in Gaussian averaging.}
Gaussian averaging~\cite{ADRS,ADS,AS} combines residuals of the same parity, since
their average is again a residual. The product of their Gaussian weights
factors into a weight on the midpoint at a smaller width and a weight on
the half-difference. The apparent difficulty is that the inputs are
spread over as many as $2^n$ parity classes.

Take the inputs in a translate $K-t$ of a sublattice
$2L\subseteq K\subseteq L$ of index $I$. There are now only $2^n/I$
classes to pair in, yet \emph{every} point $u-t\in L-t$ can still be
obtained, for instance by averaging $-t$ and $2u-t$. The price is a bias.
For a given midpoint, the half-difference must lie in $K-u$. We choose
the sublattice so that these cosets have nearly equal Gaussian masses.
One random shear of the basis suffices. A parity estimate for this shear
lifts to all the higher powers of two needed along a tree of averages.

Many potential averages use the same samples. At the final step we keep
the first arrival on each side in each class modulo $4L$. For a prescribed
parity of the midpoint, each left class has just one possible right class.
If we multiply the supply on both sides by $X$, the expected number of
potential pairs grows by $X^2$, while competition for a given class grows
by only $X$. This tradeoff determines the first sublattice index. A random
ordering lets us make the calculation on a prefix with the desired expected
counts. The algorithm need never learn the normalizing constant that
determines this prefix, since later arrivals cannot undo an earlier pair.

To obtain the shifted samples at the leaves, we recursively tabulate
one lower-dimensional projection for all the trees of this call and
sample the remaining short directions one coordinate at~a~time.

Finally it suffices to reach $y=x+2z$ for a short error $z\in L$.
Centered Gaussian samples give a set of moves containing some $a'$ within
$\norm z/5$ of $z$. Choosing a shortest $y-2a'$ over all moves contracts
the squared error by a factor of at most $7/25$, without knowing $x$.
The same moves serve every guess of $h$. This sharing gives the second
term of \eqref{eq:overview-cost}. For related uses of corrections within
a parity class see~\cite{KKL}.

\section{Preliminaries}\label{sec:preliminaries}

We work in the real span of each lattice and replace the target by its
orthogonal projection onto that span. This changes all squared distances
by the same constant. From now on $m$ denotes the current lattice rank
and $n$ the original rank. For a translate $C=L-t$ put
\[
 D(C)=\min_{x\in C}\norm{x}^2,\qquad
 \N_\Delta(C)=\{x\in C:\norm{x}^2\le D(C)+\Delta\}\quad(\Delta\ge0).
\]
The parity classes $C/(2L)$ are the cosets of $2L$ contained in $C$.
We write $K_C(\Delta)$ for the number meeting $\N_\Delta(C)$. The closed Voronoi cell of $L$
at zero is $\V=\{x:2\ip{x}{z}\le\norm{z}^2\text{ for every }z\in L\}$.
Thus $x\in C$ is shortest in $C$ exactly when $x\in\V$, and shortest in its
parity class exactly when $x\in2\V$.

All logarithms are to base two. We write $A\lesssimstar B$ if
$A\le B\,2^{o(n)}\poly(\bits)$, where $\bits$ is the input length and the $o(n)$
is uniform in the input. For amplification put $L_*=n+\lceil\log(2+\bits)\rceil$.
We count time on a randomized word RAM with
$O(n+\log(2+\bits))$-bit words and measure space in bits.

\paragraph{Gaussian mass.}
For $s>0$ let $\rho_s(x)=\exp(-\pi\norm{x}^2/s^2)$ and extend functions on
points to discrete sets by summation. The discrete Gaussian $D_{C,s}$ assigns
probability $\rho_s(x)/\rho_s(C)$ to $x\in C$. Write $W_s=\rho_s(L)$ and
$g_s=\log(W_s/W_{s/2})$. For any lattice $K$ of rank $k$ and any shift $y$,
\begin{equation}\label{eq:poisson}
 \rho_s(y)\rho_s(K)\le\rho_s(K+y)\le\rho_s(K),
 \qquad \rho_s(K)/s^k \text{ is nonincreasing in }s .
\end{equation}
Pairing $z$ with $-z$ gives the lower bound. For the other two assertions, Poisson
summation in the span of $K$ expresses $\rho_s(K+y)/s^k$ as
$(\det K)^{-1}\sum_{v\in K^*}\rho_{1/s}(v)\cos(2\pi\ip{v}{y})$ for $y$ in that
span. A perpendicular component contributes a factor at most one.

\paragraph{Excess over the minimum in a translate.}
Set $\kappa=\pi/\ln 2$ and $Q_s(x)=\kappa\norm{x}^2/s^2$. We will compare points
in \emph{different} translates. The following function subtracts the appropriate
minimum at each point.
\[
 E_s(x)=Q_s(x)-\min_{z\in x+L}Q_s(z)
       =\max_{\ell\in L}\frac{\kappa}{s^2}
           \big(2\ip{x}{\ell}-\norm{\ell}^2\big).
\]
In particular, $E_s$ is even and convex on the entire span. Put
$S_s(x)=2^{-E_s(x)}$ and $\Phi_s(C)=S_s(C)/W_s$. Equivalently,
$\Phi_s(C)=\rho_s(C)/(\rho_s(x)W_s)$ for any shortest $x\in C$.
If $x-y=c\ell$ for $\ell\in L$, moving both points inward by $\ell$ gives
\begin{equation}\label{eq:inward}
 E_s(x)+E_s(y)=E_s(x-\ell)+E_s(y+\ell)+2(c-1)Q_s(\ell).
\end{equation}
Indeed, each point stays in its own translate, so the two subtracted minima cancel.

Let $K=L$ or $2L$, and let $P$ be a coset of $2K$ in $C$. Writing a pair
of points in $P$ by its half-difference $f\in K$ and midpoint in $P-f$ gives
\begin{equation}\label{eq:cosets}
 S_{\sqrt2s}(P)^2=\sum_{f\in K}\rho_s(f)S_s(P-f),
 \qquad S_{\sqrt2s}(P)\le\rho_s(K).
\end{equation}
The identity is \eqref{eq:inward} with $c=2$. For the bound take $P$ maximizing
$S_{\sqrt2s}(P)$ in $C$, use $S_s(P-f)\le S_{\sqrt2s}(P)$ and cancel one factor.
Consequently $1\le\Phi_s(C)\le2^m$, by \eqref{eq:poisson} and summation over
parity classes. The sum and difference of two lattice points run bijectively
over pairs of the same parity.~Hence
\begin{equation}\label{eq:mass-ratio}
 W_{s/\sqrt2}^2=\sum_{P\in L/2L}\rho_s(P)^2\le W_s W_{s/2},
\end{equation}
where the last step uses \eqref{eq:poisson} on $2L$.

\paragraph{Two algorithmic inputs.}
For \cref{thm:main}, we use Theorem~1.3 and Corollary~1.4 of
Gao, Han and Hu, rounding both resource exponents up to $0.42$.

\begin{theorem}[SVP and centered Gaussian sampling {\cite{GDD}}]\label{thm:gdd}
On a nonsingular rational basis of rank $m$, each task below takes
$2^{0.42m+o(m)}$ time and bit space up to polynomial input factors.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,nosep]
\item Find a shortest nonzero vector with constant success probability.
\item Draw one centered Gaussian sample at any positive rational width.
\end{enumerate}
For every efficiently computable $f\colon\mathbb N\to\Z_{\ge1}$ of
polynomial growth, the sampler in \textup{(ii)} achieves the following
accuracy. Its output law is within total variation $2^{-f(m)}$ of a
distribution whose point probabilities differ from the target probabilities
by a factor of at most $1+1/f(m)$ in either direction.
\end{theorem}

We need two consequences for a rational basis $B$ of full column rank. With
constant probability we can find a nonzero vector of length at most
$2\lambda_1(L)$, where $\lambda_1$ is the shortest nonzero length. On
the original lattice, for any positive rational $s^2$, we can sample so
that each event of probability $p$ under $D_{L,s}$ has probability at
least $p/4-2^{-n-8}$.
Indeed, absorb the width into the Gram matrix $G=B^\top B/s^2$ and take a
rational square basis $B'$ with
$(1-1/(2m))G\preceq {B'}^\top B'\preceq G$, by approximating the square roots
in a rational $LDL^\top$ factorization from below. On mapping coefficients
back, no unnormalized weight has decreased, and the normalizer has grown by
at most $(1-1/(2m))^{-m/2}\le2$ by \eqref{eq:poisson}. Take $f(n)=n+8$ for
sampling. The same comparison at $s=1$ gives the length guarantee.

\Needspace{7\baselineskip}
For \cref{thm:transfer} it suffices to handle integer weights of absolute
value at most $P^{11}$. For \cref{thm:main} we use Theorem~19 of Alman
and Vassilevska Williams with $\nu=11$.

\begin{theorem}[Zero-Weight Triangle {\cite{AVW}}]\label{thm:avw}
For each fixed $\nu\ge1$, Zero-Weight Triangle on a complete tripartite
graph with $P$ vertices per part and integer edge weights of absolute
value at most $P^\nu$ can be decided deterministically in
$O(P^{3-0.0017})$ time.
\end{theorem}

\paragraph{Gaussian mass on cosets.}
For a finite-index sublattice $A$ of $L$, a shift $y$ and $w>0$, write
\[
 F_w(A,y)=[L:A]\,\frac{\rho_w(A+y)}{\rho_w(L+y)} .
\]
This is the mass of one coset divided by the average coset mass.
When $2L\subseteq A$, a single centered estimate controls every shift
and every larger width.

\begin{lemma}\label{lem:center}
If $2L\subseteq K\subseteq L$, then for every $w\ge s>0$ and every
shift $y$ we have $|F_w(K,y)-1|\le F_s(K,0)-1$.
In particular $g_s$ is nondecreasing in $s$.
\end{lemma}
\begin{proof}
Put $T(y)=\rho_s(K+y)$. For $v\in L$ the sum and difference map gives
\[
 T(y)T(v)=\sum_{c\in K/2K}
 \rho_{\sqrt2s}(2K+c+y+v)\rho_{\sqrt2s}(2K+c+y-v)
 \le T(y+v)T(0).
\]
Since $2v\in K$, the two lists are permutations of each other.
Cauchy--Schwarz bounds their inner product by the sum of squares of
the first list, which equals $T(y+v)T(0)$ by the same identity.

For $u,v\in L/K$ put $p_u=T(u+y)/\rho_s(L+y)$ and $q_v=T(v)/W_s$.
Summing $p_uq_v\le p_{u+v}q_0$ over $v$ gives $p_u\le q_0$.
Using $p_{u+v}q_v\le p_uq_0$ and $q_v\le q_0$ gives, for $I=[L:K]$,
\[
 1-Ip_u\le\sum_v p_{u+v}(1-q_v/q_0)\le Iq_0-1.
\]
This proves the claim at $s$. Multiply through by $\rho_s(L+y)$
and convolve in $y$ with a normalized Gaussian of width
$\sqrt{w^2-s^2}$ for $w>s$. Both lattice sums acquire the same factor
$(s/w)^m$. Taking $K=2L$ and $y=0$ gives the monotonicity of $g_w$
(since $F_w(2L,0)=2^{m-g_w}$).
\end{proof}

\section{The CVP Algorithm}\label{sec:algorithm}

Fix $C=L-t$ of rank $n$ and write $D=D(C)$. We use the same list
construction twice. In the direct search we must leave enough time to
correct a potentially long list. In the second search we must be able to
afford many calls, each on two translates of much smaller Gaussian mass.

Choose small positive constants $\alpha\ll\beta\ll\gamma$, fixing $\gamma$
first, then $\beta$, then $\alpha$. Put
\[
 d_-=\lfloor\alpha n\rfloor,\qquad b=\lfloor\beta n\rfloor,\qquad
 d_+=\lfloor\gamma n\rfloor,\qquad F=2^{d_+}.
\]
We take $p=0.59$ and $\lambda=0.60$. For $d\in\{d_-,d_+\}$ call a
width $w$ admissible for $d$ if
\begin{equation}\label{eq:width}
                     16d\le g_w\le17d .
\end{equation}
The algorithm tries a polynomial-size grid containing an admissible pair
$s\le s_+$ for $d_-,d_+$, respectively. It never evaluates $g_w$.

\Needspace{18\baselineskip}
\begin{proposition}[List construction]\label{prop:list}
A request specifies a translate $C'$ of $L$, a grid width $w$,
$d\in\{d_-,d_+\}$, $0\le a\le n$ and a tolerance $\Delta\ge0$ using
$\poly(\bits)$ bits of rational data.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,nosep]
\item \emph{Preprocessing.} In time $T_{\rm pre}\lesssimstar 2^{0.42n+136d_+}$ we can
preprocess $L$ and construct the grid, with failure probability at most
$\exp(-\Omega(L_*^2))$.
\item \emph{Per call.} Every request, even on failure, takes time
\begin{equation}\label{eq:list-cost}
 T_{\rm list}\lesssimstar 2^{n-d}+2^{a+155d}.
\end{equation}
\item \emph{Guarantee.} Fix any successful preprocessing outcome and any
request with $w$ admissible for $d$, $\Phi_w(C')\le2^a$ and
$\kappa\Delta/w^2\le d$. Except with probability $\exp(-\Omega(L_*^2))$
over the fresh coins of this call, the returned list $\mathcal S$ has at
most one point per parity class and satisfies
\begin{equation}\label{eq:sandwich}
 \N_\Delta(C')\cap\tfrac32\V\ \subseteq\ \mathcal S\
 \subseteq\ \N_\Delta(C')\cap3\V,\qquad |\mathcal S|\le2^{\lceil a\rceil+18d}.
\end{equation}
\end{enumerate}
\end{proposition}

The smaller cell in \eqref{eq:sandwich} will contain the points we need.
The larger one limits the number of ways in which sums can coincide modulo
a small multiple of $L$. For $h\in L/2L$, using any representative,~write
\[
                  A_h=L+h/2-t,\qquad B_h=L+h/2 .
\]
Both $u+v$ and $u-v$ lie in $C$ whenever $u\in A_h$ and $v\in B_h$.

\Needspace{9\baselineskip}
\begin{proposition}[Searching two lists]\label{prop:search}
Fix $h\in L/2L$. Let $s$ be admissible for $d_-$ and put $H=bs^2$.
Suppose $U\subseteq A_h\cap3\V$ and $V\subseteq B_h\cap3\V$ are nonempty,
each has at most one point per parity class and at most $2^{\lambda n}$ points,
and
\begin{equation}\label{eq:joint}
              \max_{u\in U}\norm{u}^2+\max_{v\in V}\norm{v}^2\le D+3H .
\end{equation}
In time $T_{\rm search}\lesssimstar 2^n/F$ we can find, with probability
at least $1/4$, an $r\in C$ such that
\[
                   \norm r\le\min_{u\in U,\,v\in V}\norm{u+v}.
\]
\end{proposition}

Allowing $r$ outside $U+V$ is useful. The search recombines parts of different
representations, and a new combination can improve on all the original ones.

Each inspection keeps the shorter of the current residual and the candidate
after verifying membership in $C$. A failed call ends only that attempt.

\begin{algorithm}[H]
\caption{Exact Euclidean CVP on $C=L-t$}\label{alg:cvp}
\KwIn{A basis $B$ of $L$ and a target $t$.}
\KwOut{The coefficients of the best verified lattice point in the input basis.}
Initialize the best residual $r\gets -t$ and take $c_0$ to be a sufficiently
large absolute constant\;
Preprocess $L$ as in \cref{prop:list}\;
\ForEach{ordered grid pair $s\le s_+$}{
  Set $H\gets bs^2$ and give the two searches separate time limits\;
  Construct the list for $(C,s,d_-,n-b,0)$ and inspect its entries\;
  \For{$j=1,\ldots,\lceil c_0\,2^b L_*^2\rceil$}{
    Draw $h\in L/2L$ independently and uniformly\;
    Construct $U$ for $(A_h,s_+,d_+,pn,H)$ and $V$ for $(B_h,s_+,d_+,pn,H)$\;
    \If{$1\le |U|,|V|\le 2^{\lambda n}$}{
      Run the two-list search on $U,V$ and inspect its output\;
    }
  }
}
\Return the coefficients of $r+t$ in the input basis\;
\end{algorithm}

\paragraph{Why one of the searches succeeds.}
Fix an admissible pair. We use the following estimates at widths $s$ and
$s_+$, respectively.
\begin{equation}\label{eq:two-counts}
 \Phi_s(C)\le K_C(2H)+2^{n-\kappa b},\qquad
 \sum_{h\in L/2L}\Phi_w(L+h/2-t')\le3^n\quad(w>0,\ t'\in\spanR L).
\end{equation}
Indeed, each parity class contributes at most one to $\Phi_s(C)$ by
\eqref{eq:cosets}. On a class missing $\N_{2H}(C)$ we have
$S_s(x)=S_{\sqrt2s}(x)^2\le2^{-\kappa b}S_{\sqrt2s}(x)$, proving the first bound.

For the second, partition $\tfrac12 L-t'$ modulo $\tfrac32 L$, and take a class
$P$ maximizing $S_w(P)$. For $x,y\in P$ we have $x-y=3\ell/2$ for some
$\ell\in L$. Equation~\eqref{eq:inward} gives
$E_w(x)+E_w(y)\ge E_w(x-\ell)+Q_w(\ell)$. For each $\ell$, the point $x-\ell$
ranges over $P-\ell$. Hence
\[
 S_w(P)^2\le\sum_{\ell\in L}\rho_w(\ell)S_w(P-\ell)\le W_w S_w(P).
\]
There are $3^n$ classes. Regrouping their mass by translates of $L$ gives
the claim. This argument uses the minimum in each point's own translate.

If $K_C(2H)\le2^{n-b}/2$, then $\Phi_s(C)\le2^{n-b}$ for large $n$.
The first list contains every closest residual since $\V\subseteq\tfrac32\V$.
Its construction costs $\lesssimstar 2^{n-d_-}+2^{n-b+155d_-}$.

Otherwise fix a shortest $x\in C$. From each class meeting $\N_{2H}(C)$
choose one shortest member $y$. The differences $h=x-y\bmod 2L$ are distinct.
Call such a difference \emph{usable} if both $\Phi_{s_+}(A_h)$ and
$\Phi_{s_+}(B_h)$ are at most $2^{pn}$. Applying \eqref{eq:two-counts} with
$t'=t$ and $t'=0$ shows that at most $2\cdot3^n2^{-pn}=o(2^{n-b})$ labels
violate either bound. A uniform label is therefore usable with probability
at least $2^{-b}/4$.

For such a label, $c=(x+y)/2\in A_h$ and $f=(x-y)/2\in B_h$ belong to
$\tfrac32\V$ since $x\in\V$ and $y\in2\V$. Write $D_A=D(A_h)$ and $D_B=D(B_h)$.
Applying the parallelogram identity to shortest points on the two sides
gives $D_A+D_B\ge D$, since both signs give legal residuals. Consequently
\begin{equation}\label{eq:three-gaps}
 \underbrace{\big(\norm c^2-D_A\big)}_{\ge0}
 +\underbrace{\big(\norm f^2-D_B\big)}_{\ge0}
 +\underbrace{(D_A+D_B-D)}_{\ge0}
 =\frac{\norm y^2-D}{2}\le H .
\end{equation}
The tolerance is valid since $\kappa H/s_+^2\le\kappa b\le d_+$.
Their lists contain $c,f$, respectively, and their upper bounds give
\eqref{eq:joint}. Both lengths are at most $2^{\lceil pn\rceil+18d_+}\le2^{\lambda n}$.
\cref{prop:search} therefore finds a shortest residual with
constant probability. The total cost of the second search is
$\lesssimstar 2^{b+n-d_+}$, which is at most the direct search budget
when $\alpha+\beta<\gamma$.

\section{Searching Two Lists}\label{sec:search}

Fix the lists of \cref{prop:search}, write $u=|U|$, $v=|V|$, and
recall that $F=2^{d_+}$. If $uv\le 2^n/F$, we examine every pair.
Otherwise both lists have more than $2^{(1-\lambda)n}/F$ elements.
Fix a shortest sum $p_*+q_*$ in $U+V$. We may split either summand.
For now we split $p_*$.

\subsection{Choosing entire groups of pairs}

Every $p'\in U$ gives a representation of $p_*$ as a midpoint plus a
half-difference. Fixing a single partner $p'$ would give us one
representation of every $p\in U$, but no two pairs would have the same
parity difference. Instead group \emph{all} ordered pairs by
$i=p-p'\bmod 2L$. For each nonempty group
$G_i=\{(p,p')\in U^2:p-p'\equiv i\pmod{2L}\}$ form the sets
\[
 W_i=\{(p+p')/2:(p,p')\in G_i\},\qquad
 Z_i=\{(p-p')/2:(p,p')\in G_i\}.
\]
All half-differences in a group agree modulo $L$. Thus for \emph{any}
$w\in W_i$ and $z\in Z_i$, both $w+z$ and $w-z$ lie in the translate
containing $U$. In particular $w+z+q\in C$ for every $q\in V$, even if
$w+z\notin U$. This freedom to use the full rectangle $W_i\times Z_i$
lets us minimize over three independent variables.

\begin{figure}[!hb]
 \centering
 \begin{tikzpicture}[x=0.35cm,y=0.35cm,font=\small,
   edge/.style={line width=.48pt,draw=black!55},
   block/.style={line width=.85pt,draw=figink},
   hit/.style={fill=figink}]
  \def\pairs{\foreach \x/\y in {0/4,5/4,2/3,3/3,1/2,4/2,0/1,5/1,2/0,3/0}
       {\fill[hit] (\x+.5,\y+.5) circle[radius=1.7pt];}}
  \begin{scope}[shift={(0,1.5)}]
   \draw[step=1,black!25,very thin] (0,0) grid (6,5);
   \draw[edge] (0,0) rectangle (6,5);
   \pairs
   \node[above] at (3,5) {$Z_i$};
   \node[left] at (0,2.5) {$W_i$};
  \end{scope}
  \draw[-{Latex[length=4pt]},semithick] (7,4) -- (10,4);
  \begin{scope}[shift={(11,1.5)}]
   \fill[figaccent!13] (0,0) rectangle (6,5);
   \draw[step=1,figaccent!35,very thin] (0,0) grid (6,5);
   \draw[edge,figaccent] (0,0) rectangle (6,5);
   \pairs
  \end{scope}
  \draw[-{Latex[length=4pt]},semithick] (18,4) -- (21,4);
  \begin{scope}[shift={(22,0)}]
   \fill[black!7] (0,0) rectangle (8,8);
   \fill[figaccent!13] (0,0) rectangle (6,5);
   \draw[step=1,black!23,very thin] (0,0) grid (8,8);
   \draw[edge,figaccent] (0,0) rectangle (6,5);
   \draw[block,step=4] (0,0) grid (8,8);
   \pairs
   \node[right] at (8,2) {$T$};
  \end{scope}
  \node at (3,-1.2) {Original pairs};
  \node at (14,-1.2) {All of $W_i\times Z_i$};
  \node at (26,-1.2) {Blocks of side $T$};
 \end{tikzpicture}
 \caption{One selected parity difference $i$. A dot represents the midpoint and
 half-difference of an ordered pair. Recombining the two coordinates fills a
 $5\times6$ rectangle. With $T=4$, duplicating entries along the two edges
 gives four full blocks. The cost depends on both the area of the rectangle
 and its side lengths.}
 \label{fig:rectangles}
\end{figure}

We can sample entire rectangles as in \cref{fig:rectangles} while
inspecting only $O(u)$ pairs in expectation. Identify $L/2L$ with $\F_2^n$, set $k=\lfloor\log u\rfloor$,
and choose independently a uniform linear map
$\Psi:\F_2^n\to\F_2^k$ and a uniform $\eta\in\F_2^k$.
Keep all groups with $\Psi(i)=\eta$. To find them, fix $p_0\in U$,
bucket each $p$ by $\Psi(p-p_0\bmod 2L)$, and pair each bucket $\chi$
with bucket $\chi+\eta$. Group these pairs by their actual parity difference
and remove duplicates within each of the two sets. The expected number
of pairs inspected is $2^{-k}u^2\le 2u$.

Since $U$ has at most one point of each parity, the $u$ partners of
$p_*$ give distinct labels. Their selection events are pairwise
independent, since for $i\ne j$ the value $\Psi(i-j)$ is uniform
and the offset is independent. The number $Y$ of selected labels among
them satisfies $\E Y\ge1$ and $\E Y^2\le(\E Y)^2+\E Y$. Hence
$\Pr[Y>0]\ge(\E Y)^2/\E Y^2\ge1/2$. On this event at least one selected
$W_i+Z_i+V$ contains $p_*+q_*$.

\subsection{The cost of recombining pairs}

Write $w_i=|W_i|$, $z_i=|Z_i|$, and $P(X)=|X+X|+|X-X|$.
We need to bound both the total area $\mathcal A=\sum_i w_i z_i$
and the sum of side lengths $\sum_i(w_i+z_i)=P(U)$.
Indeed, a difference determines its label, and so does a sum since
$2p'$ is fixed modulo $2L$. The area counts all recombinations.
The side lengths will pay for rounding each rectangle up to whole blocks.

Use the cold width $s$ throughout this subsection. Put $Q=Q_s$,
$[x,y]=\kappa\ip{x}{y}/s^2$, $D_0=\kappa D/s^2$, and $e_0=3\kappa b$.
For a finite nonempty set $X$ write $M(X)=\max_{x\in X}Q(x)$, so that
$M(U)+M(V)\le D_0+e_0$. We first bound the number of possible short
differences by
\begin{equation}\label{eq:short-differences}
 \big|\{\ell\in L\cap24\V:Q(\ell)\le60e_0\}\big|
 \le 2^{60e_0}\frac{\rho_s(L)}{\rho_{s/64}(L)}
 \le 2^{180\kappa b+102d_-}\le F .
\end{equation}
Indeed, these vectors are distinct modulo $64L$, since
$48\V\cap64L=\{0\}$. Pairing opposite vectors of $64L$ gives
$\rho_s(\ell+64L)\ge 2^{-60e_0}\rho_{s/64}(L)$ for each of them.
The remaining bounds use $g_{s/2^j}\le g_s\le17d_-$ for $0\le j<6$
by \cref{lem:center} and \eqref{eq:width}. The last inequality uses
$180\kappa\beta+102\alpha<\gamma$ for sufficiently~large~$n$.

To count pairs of vectors we will record only their sum modulo a
sublattice. An inward shift bounds the change in the sum in a collision.
Near orthogonality then bounds the change in each summand separately.

\begin{lemma}\label{lem:signed-sums}
Fix $(r,e)\in\{(2,e_0),(1,5e_0)\}$. Let $X,Y\subseteq6\V$ be finite
nonempty subsets of the respective translates containing $U,V$,
with $M(X)+M(Y)\le D_0+e$. For all signs
$\sigma_j,\delta_j\in\{-1,1\}$, $1\le j\le r$,
\[
 \left|\sum_{j=1}^r \sigma_j X\right|
 \left|\sum_{j=1}^r \delta_j Y\right|\le (r+1)^n F^2 .
\]
\end{lemma}

\begin{proof}
For $x\in X,y\in Y$, all four points $\pm x\pm y$ lie in $C\cup(-C)$.
Both $Q(x+y)$ and $Q(x-y)$ are therefore at least $D_0$.
Thus $|[x,y]|\le e/2$, and each of the four points has excess at most
$2e$. For a pair $(p,q)$ in the two sumsets,
$(p+q)/r$ is an average of $r$ such combinations. They may belong
to different translates, but convexity on the whole space gives
$E_s((p+q)/r)\le2e$.

For fixed signs all $p+q$ lie in one translate of $L$. Record their
classes modulo $(r+1)L$. If $(p,q)$ and $(\tilde p,\tilde q)$ have the
same class, put $\Delta_p=p-\tilde p$ and $\Delta_q=q-\tilde q$.
Then $\Delta_p+\Delta_q=(r+1)\ell$ for some $\ell\in L$. The two averages
differ by $(1+1/r)\ell$, so \eqref{eq:inward} gives $2Q(\ell)/r\le4e$.
Expanding each difference into $2r$ terms gives
$|[\Delta_p,\Delta_q]|\le2r^2e$. Consequently
\[
 Q(\Delta_p)+Q(\Delta_q)=(r+1)^2Q(\ell)-2[\Delta_p,\Delta_q]
 \le \bigl(2r(r+1)^2+4r^2\bigr)e\le60e_0 .
\]
Both differences lie in $L\cap24\V$. Relative to one fixed pair in
the class there are at most $F^2$ choices by \eqref{eq:short-differences}.
There are $(r+1)^n$ classes.
\end{proof}

Apply the lemma with $r=2$ to $U,V$, choosing the second sign on each
side independently. Adding the four bounds gives
$P(U)P(V)\le4\cdot3^nF^2$. For the lists of nearest components in
the half-integer cube, each product is exactly $3^n$, since a free
coordinate contributes three possible sums and three possible
differences. For the analysis relabel the sides, the minimizing pair and
the resulting groups so that $P(U)/u^2\le P(V)/v^2$. The algorithm tries
both orientations without computing either sumset. Bounding the smaller
ratio by the geometric mean gives the first of the following two estimates.
\begin{equation}\label{eq:rectangle-bounds}
 P(U)\le 2\cdot3^{n/2}F\,u/v,\qquad
 \mathcal A\le (2^nF^2/v)^2 .
\end{equation}

To prove the area bound, let $D_U$ be the minimum of $Q$ on the
translate containing $U$. Pairing a minimizer with any $q\in V$
and averaging the two signs gives $D_U+Q(q)\ge D_0$. Hence
$M(U)\le D_U+e_0$.
For $w\in W_i,z\in Z_i$, take original pairs yielding $(w,z_1)$
and $(w_1,z)$. The other recombination $w_1\pm z_1$ lies in the
same translate, so $Q(w_1)+Q(z_1)\ge D_U$. The parallelogram identity
on the original pairs now gives
\[
 Q(w)+Q(z)\le2M(U)-Q(w_1)-Q(z_1)\le D_U+2e_0 .
\]
Since each of $Q(w\pm z)$ is at least $D_U$, each is at most $D_U+4e_0$.
The set $X$ of all these endpoints lies in $6\V$ and satisfies
$M(X)+M(V)\le D_0+5e_0$. The lemma with $r=1$ gives $|X|v\le2^nF^2$.
The ordered pair $(w+z,w-z)$ recovers $w,z$ and $i=2z\bmod 2L$,
so $\mathcal A\le|X|^2$.

\subsection{Minimizing over a block}\label{sec:block}

For three vectors $x_i,y_j,z_k$, assign the edge $ij$ weight
$\norm{x_i}^2+2\ip{x_i}{y_j}$ and define the other two weights
cyclically. Their sum is $\norm{x_i+y_j+z_k}^2$. All vectors here
belong to $\tfrac14(L+\Z t)$, so one scaling determined by the input
makes the weights integral. We need a minimizing triple for these
weights, whereas \cref{thm:avw} decides whether a triangle
has weight zero for polynomially bounded weights.

\begin{lemma}\label{lem:triangle}
For every $T\ge1$, given three $T\times T$ integer matrices $A,B,C$
with entries of at most $b_{\rm in}$ bits, one randomized attempt finds
a triple minimizing $A_{ij}+B_{jk}+C_{ki}$ with probability at least $11/16$.
The attempt may report failure. Its time and bit space on every execution
are $O(T^{3-0.0017}\poly(b_{\rm in}+\log T))$.
\end{lemma}

\begin{proof}
The case $T=1$ is immediate. Number each part from $0$ to $T-1$. Subtract the minimum of each
matrix from its entries, multiply by $T^3$, and add $iT^2,jT,k$ to
the respective edges. This preserves strict comparisons and encodes
the minimizing triple in the minimum modulo $T^3$.

Let $b_{\rm enc}\ge1$ be a common bit length for the new weights, with
$b_{\rm enc}=O(b_{\rm in}+\log T)$. Write $m_\ell$ for the minimum after
dropping $\ell$ low bits from each edge. Restoring one bit per edge gives
\[
 m_{b_{\rm enc}}=0,\qquad 2m_{\ell+1}\le m_\ell\le 2m_{\ell+1}+3 .
\]
Starting at $\widehat m_{b_{\rm enc}}=0$, for $\ell=b_{\rm enc}-1,\ldots,0$
try the four candidates
$2\widehat m_{\ell+1}+\{0,1,2,3\}$ in order, subtracting the candidate
from one matrix and testing for a zero sum. Set $\widehat m_\ell$
to the first accepted candidate, reporting failure if none passes.

The test may accept a false equality but always accepts a true one.
Thus $\widehat m_\ell\le m_\ell$ by induction. The first candidate
is at most $m_\ell$, and if the four reach $m_\ell$ the test must
accept by then. Decode $\widehat m_0\bmod T^3$ and check the triple
against the full weights including the encoded indices. If the triple
attains $\widehat m_0$, it is optimal. Otherwise report failure.

For the test, round $\max(2,T,b_{\rm enc})$ up to a power of two $P$ and
put $K=P^{10}$, $M=2^{b_{\rm enc}+3}$. Draw one uniform $r\bmod KM$ and
reuse it for every bit and every candidate of this attempt.
Replace each signed weight $w$ by
$f(w)=\lfloor(rw\bmod KM)/M\rfloor$ and test whether the three
compressed weights sum to $0,-1$ or $-2$ modulo $K$. Just seven totals
in $[0,3K-3]$ have these residues. Subtract each in turn from one
matrix, duplicate vertices to size $P$, and call the algorithm
of \cref{thm:avw}. Absolute weights are at most $2K\le P^{11}$.

For a true zero, the three discarded remainders sum to $0,M$ or
$2M$, proving acceptance. For a nonzero sum $e$ with $|e|<M$,
acceptance requires $re\bmod KM\in[-2M,3M)\bmod KM$.
This has probability $5/K$, since $\gcd(e,KM)$ divides $M$ and
the product is uniform on multiples of that gcd. The first error must
occur on the exact computation path, where both candidate values and
triangle sums are below $3\cdot2^{b_{\rm enc}}<M$. A union bound over
the at most $4b_{\rm enc}T^3$ differences gives failure probability at most
$20b_{\rm enc}T^3/K\le20/P^6\le5/16$. The attempt makes $O(b_{\rm enc})$
calls on parts of size $P=O(T+b_{\rm enc})$. Each call uses at most
$O(P^{3-0.0017}\log P)$ bits by its deterministic time bound.
Reusing the workspace gives the stated bounds.
\end{proof}

\begin{proof}[Proof of \cref{prop:search}]
Try both choices of the side to split, with separate time limits.
Analyze the choice satisfying \eqref{eq:rectangle-bounds}.
Set $T=2^{\lfloor\tau n\rfloor}$, where $\tau>0$ and $\lambda+\tau+\gamma<1$
ensures $2\le T\le v$. Split each selected $W_i,Z_i,V$ into blocks
of size $T$, repeating entries to fill the last block. Make one attempt
per triple of blocks using \cref{lem:triangle}, with fresh randomness.
Keep the shortest verified residual. For $\theta=0.001$ each attempt costs
$O(T^{3-\theta})$ up to polynomial input factors.

Group $i$ requires at most $(w_i+T)(z_i+T)(v+T)/T^3$ calls.
There are at most $P(U)/2$ nonempty groups. Hence
\[
 \sum_i(w_i+T)(z_i+T)
 \le\mathcal A+(T+T^2/2)P(U)\le\mathcal A+T^2P(U).
\]
Each group is selected with probability at most $2/u$. Using
$v+T\le2v$, \eqref{eq:rectangle-bounds}, and $uv>2^n/F$, the
expected time before imposing the limit is
\[
 \begin{aligned}
 \E[\mathrm{time}]
 &\lesssimstar u+v+\frac vu T^{-\theta}
       \bigl(\mathcal A+T^2P(U)\bigr)\\
 &\lesssimstar 2^{\lambda n}+2^nF^5T^{-\theta}
       +3^{n/2}FT^2
 \lesssimstar 2^n/F ,
 \end{aligned}
\]
since $6\gamma<\theta\tau$ and $\tfrac12\log 3+2\tau+2\gamma<1$.
For example, $\tau=0.10$ permits any sufficiently small $\gamma>0$.
Condition on the selected groups before imposing the time limit. If they
cover $p_*+q_*$, fix one block triple containing such a representation.
Its single attempt succeeds with conditional probability at least $11/16$.
Only that block needs to succeed, since we compare verified residuals.
Limit each orientation to sixteen times the common upper bound on expected
work, including the selection of pairs. The favorable orientation times out
with probability at most $1/16$ by Markov's inequality. Thus the probability
of returning a residual of length at most $\norm{p_*+q_*}$ is at least
\[
              \frac12\cdot\frac{11}{16}-\frac1{16}
               =\frac9{32}>\frac14 .
\]
\end{proof}

\section{Averaging on Sublattices}\label{sec:averaging}

Suppose that we draw both inputs to an average from $K-t$, where
$2L\subseteq K\subseteq L$. In rank $m$ this leaves just $2^m/[L:K]$
parity classes in which to look for pairs. Yet every $u-t\in L-t$ is
still a possible midpoint, for instance of $-t$ and $2u-t$.
To use this saving repeatedly we must account for the pairs lost to
earlier arrivals and for the change in the weight of each midpoint.

\subsection{Which pairs survive?}

Consider a tree of depth $J\ge1$, with the root at level zero.
Each internal node has $M$ groups of two children, one left and one right.
At each leaf fill $N_0$ slots with samples from a discrete law $\pi$,
independently over all slots of all leaves. Process the slots in one
uniform random permutation independent of their values, completing
all operations triggered by one slot before reading the next. Each new
run uses fresh samples and a fresh permutation.

Within each group fix a key function on each side, a relation of
compatible key pairs, and an output function of two record values.
Keep the first record of each key on each side. As soon as both records
of a compatible key pair are present, emit their output once. At every
nonroot node the compatible key pairs in each group must form a matching.
At the root we require this only of the key pairs capable of producing
a value in a fixed set $\mathcal E$. Stop after $B_0\ge1$ root outputs,
keeping all of them. Records of equal value count separately.

Give the slots independent uniform times in $[0,1]$, independent of
their values, and read them in time order. Fix $t_*\in[0,1]$.
Using only slots arriving by $t_*$, form \emph{all} compatible pairs
recursively, ignoring both the first-arrival rule and the cap.
A \emph{potential history} specifies one group at each participating
internal node and one slot at each participating leaf. Its value
is determined by these choices. The expected counting measure of
potential histories starts at $N_0t_*\pi$ per leaf. At each group take
the product of the two child measures, restrict to compatible pairs
and sum by output value, then add over groups. This recursion is exact
because the two subtrees are independent.

This freedom to choose $t_*$ removes a normalization problem. If we
want expected counts $\nu$ of total mass $0<v\le N_0$ at each leaf and
can sample from $\pi=\nu/v$, we take $t_*=v/N_0$ in the analysis.
Only the permutation is needed to run the algorithm.
\par\goodbreak
\begin{samepage}
\begin{lemma}[Surviving histories]
Fix a tree as above, a set $\mathcal E$ satisfying the root matching
condition and $t_*\in[0,1]$.\label{lem:histories} Over the independent samples and arrival
times, let $a_0$ be the expected number of potential root histories in the
prefix with value in $\mathcal E$, and $b_0$ the expected total number.
Suppose that in each group of each level-$j$ node the expected number
of potential inputs of any one key on either side is at most $\delta_j$.
If $\delta=\sum_{j=0}^{J-1}2^{j+1}\delta_j<1$, then
\[
 \Pr[\text{some retained root output lies in }\mathcal E]
 \ \ge\ (1-\delta)^2\frac{a_0}{1+a_0}-\frac{b_0}{B_0}.
\]
\end{lemma}
\end{samepage}
\begin{proof}
Run the first-arrival rule without the cap. Distinct records emitted by
a nonroot node use disjoint slots. Indeed, each child record can be used
at most once, so the claim follows by induction. At the root the same
argument applies to the successful records.

Fix a choice of groups and slots. Reveal only the values and times of
these slots. Suppose they give a potential success that fails to survive.
At a deepest failed node both prescribed child records were emitted,
so one lost its key to an earlier record from the same child. By
disjointness, this competitor uses none of the revealed slots in its
subtree, and it cannot use slots outside that subtree.

For each prescribed child of a level-$j$ node, count all potential
competitors for its key using only unrevealed slots. Conditional on the
exposure, their expected number is at most $\delta_j$, since those
slots are still independent and deleting slots can only decrease
potential counts. We take a union bound over the $2^{j+1}$ children
at each depth, without conditioning on the location of a failure.

Thus the number $Y$ of actual successes by $t_*$ satisfies
$(1-\delta)a_0\le\E Y\le a_0$. Bound $Y(Y-1)$ by counting ordered
pairs of disjoint potential successes. For each such pair the two
success events depend on disjoint slots, so $\E[Y(Y-1)]\le a_0^2$.
For $a_0>0$, Cauchy--Schwarz gives
$\Pr[Y>0]\ge(\E Y)^2/\E[Y^2]\ge(1-\delta)^2a_0/(1+a_0)$.
The case $a_0=0$ is immediate. By Markov's inequality the prefix
exceeds the cap with probability at most $b_0/B_0$. Later arrivals
can only append outputs.
\end{proof}

\subsection{Choosing the first index}

Fix $C=L-t$, an integer $d>0$ and a width $s>0$. Put $R=2^d$ and
suppose $R^G\le\Lambda=W_s/W_{s/2}\le R^{G+1}$, leaving $G$ open for
now. Take $J\to\infty$ with $J=o(d)$ and $M=4^J$, so that a bound
of $O(1/M)$ per key gives $\delta=o(1)$ in \cref{lem:histories}.

Let $2L\subseteq K\subseteq L$, write $I=[L:K]$, and give each child
of the root reference counts $\nu_1(y)=IX S_{\sqrt2s}(y)/(MW_s)$ on
$K-t$, with a multiplier $X>0$ to be chosen. Pair records of equal
parity and emit their average. For a given midpoint $u-t\in C$ the
half-difference $f$ ranges over $K-u$ since $2u\in K$. By
\eqref{eq:inward} the two Gaussian weights multiply to
$S_s(u-t)\rho_s(f)$. Summing over $f$ and over the $M$ groups gives
\[
 M\left(\frac{IX}{MW_s}\right)^2 S_s(u-t)\rho_s(K-u).
\]
Replacing the last factor by its mean $W_s/I$ over the cosets gives
the reference count $\nu_0(u-t)=IX^2 S_s(u-t)/(MW_s)$. We justify
this replacement below.

At the root keep the first record of each key modulo $4L$ on each
side. For each $x\in C$, a left key $p+4L$ can hit $x+2L$ only with
right key $2x-p+4L$, as required by the lemma. By \eqref{eq:cosets} each key
has $S_{\sqrt2s}$-mass at most $W_{s/2}$, hence reference count at
most $IX/(M\Lambda)$.

Fix $x\in C$ with $E_s(x)\le d$. We choose the radius of a neighborhood
in $x+2L$ to retain all but an $R^{-2}$ fraction of the centered mass
on $2L$. The condition $x\in\tfrac32\V$ will enter only in the
correction~step.
\begin{equation}\label{eq:neighborhood}
 \mathcal E_x=\{x+2z:z\in L,\ Q_s(z)\le (G+3)d/3\},
 \qquad S_s(\mathcal E_x)\ge W_{s/2}/(4R).
\end{equation}
Indeed, $\rho_s(2z)=2^{-3Q_s(z)}\rho_s(z)$, so the omitted mass
is at most $R^{-(G+3)}W_s\le R^{-2}W_{s/2}$. By symmetry at least
half the remaining mass has $\ip{x}{z}\le0$, where
$S_s(x+2z)\ge R^{-1}\rho_s(2z)$. Consequently
$\nu_0(\mathcal E_x)\ge IX^2/(4MR\Lambda)$.
Increasing $I$ raises the bounds on success and competition in equal
proportion. Increasing $X$ raises the former quadratically and the
latter only linearly.

How large can we take $X$? Before restricting to the sublattice and
scaling by $I/M$, the level-one weight is $XS_{\sqrt2s}/W_s$.
We want each parity class to have weight at most $1/R$ under this measure.
\cref{sec:hit} shows that index $R$ at each subsequent step preserves
this bound down to the leaves, where the total unrestricted weight is then
at most $2^m/R$. Applying \eqref{eq:cosets} at $s$ and $s/\sqrt2$, followed
by \eqref{eq:mass-ratio}, gives
\begin{equation}\label{eq:load}
 p_1=\frac X{W_s}\max_{P\in C/(2L)}S_{\sqrt2s}(P)
 \le\frac X{W_s}\sqrt{W_sW_{s/\sqrt2}}\le X\Lambda^{-1/4}.
\end{equation}
Write $I=R^\iota$ and $X=R^\xi$. We want a count at most $1/M$
per root key, at least $R/(4M)\to\infty$ successful histories, and
$p_1\le1/R$. To meet these bounds throughout the width interval it
suffices to impose
\[
 \iota+\xi\le G,\qquad \iota+2\xi\ge G+3,\qquad \xi+1\le G/4.
\]
The first two force $\xi\ge3$, hence $G\ge16$. At $G=16$ we must take
$\xi=3$ and $\iota=13$. The total reference count at the root is then
$R^{19}\Phi_s(C)/M$.

\subsection{One random shear for the entire chain}

The midpoint calculation requires nearly equal Gaussian masses on many
cosets. \cref{lem:center} reduces the first step to a bound on
$F_s(K,0)=[L:K]\rho_s(K)/\rho_s(L)$ for one $K$ containing $2L$.
We now lift this estimate through successive powers of two.

\begin{lemma}[Lifting a parity estimate]\label{lem:lift}
Suppose $2L\subseteq K\subseteq L$ and $F_s(K,0)\le1+\eta$ for some
$s>0$ and $0\le\eta<1$. If $r\ge1$ is an integer and
$2^rL\subseteq A\subseteq L$ with $K\subseteq A+2L$, then
\[
 (1-\eta)^r\le F_w(A,y)\le(1+\eta)^r
 \qquad\text{for all }w\ge2^{r-1}s\text{ and all shifts }y.
\]
\end{lemma}
\begin{proof}
Set $B=A+2L$ and $A'=\{v\in L:2v\in A\}$. Passing to $A'$ removes
one power of two, since $2^{r-1}L\subseteq A'$. The same parity
condition survives because $A\subseteq A'$.

Choose representatives $T\subseteq A$ for $B/2L$. Since
$A\cap2L=2A'$, the same $T$ represents $A/2A'$ and
$[L:A]=[L:B][L:A']$. Splitting both masses over $T$ gives
\[
 F_w(A,y)=F_w(B,y)\sum_{c\in T}
 \frac{\rho_w(c+2L+y)}{\rho_w(B+y)}
 F_{w/2}\bigl(A',(c+y)/2\bigr).
\]
Summing \cref{lem:center} over the $K$-cosets in $B$ bounds
the first factor by $1\pm\eta$. The sum is a convex combination.
If $r=1$ then $A'=L$ and it equals one. Otherwise $w/2\ge2^{r-2}s$,
so induction bounds each term being averaged between
$(1-\eta)^{r-1}$ and $(1+\eta)^{r-1}$.
\end{proof}

\begin{figure}[!htb]
 \centering
 \begin{tikzpicture}[x=1cm,y=1cm,font=\small,
   edge/.style={line width=.72pt,draw=figink},
   vertex/.style={fill=figink},
   gridline/.style={line width=.25pt,draw=black!16}]
  \node at (2.80,3.02) {(a) Matching at the root};
  \node at (1.33,2.49) {$p$};
  \node at (4.27,2.49) {$q$};
  \foreach \row/\toRow in {0/1,1/0,2/3,3/2}{
   \draw[edge,preaction={draw=white,line width=2.9pt}]
     (1.33,2.03-.55*\row) -- (4.27,2.03-.55*\toRow);
  }
  \foreach \row/\first/\second in {0/0/0,1/2/0,2/0/2,3/2/2}{
   \fill[vertex] (1.33,2.03-.55*\row) circle (1.8pt);
   \fill[vertex] (4.27,2.03-.55*\row) circle (1.8pt);
   \node[anchor=east] at (1.24,2.03-.55*\row) {$(\first,\second)$};
   \node[anchor=west] at (4.36,2.03-.55*\row) {$(\first,\second)$};
  }
  \node at (2.80,-.35) {$p+q\equiv(2,0)\pmod{4L}$};
  \draw[black!25,line width=.45pt] (6.10,-.48) -- (6.10,3.22);
  \node at (10.86,3.02) {(b) The same coset representatives};
  \foreach \xshift/\modnum in {7.75/4,12.45/2}{
   \begin{scope}[shift={(\xshift,.46)},x=.60cm,y=.60cm]
    \foreach \i in {0,1,2,3}{
     \draw[gridline] (\i,0)--(\i,3);
     \draw[gridline] (0,\i)--(3,\i);
     \node[below=1.6pt,font=\scriptsize] at (\i,0) {$\i$};
     \node[left=1.6pt,font=\scriptsize] at (0,\i) {$\i$};
    }
    \foreach \i in {0,1,2,3}{\foreach \j in {0,1,2,3}{
     \pgfmathtruncatemacro{\residue}{mod(\i+\j,\modnum)}
     \ifnum\residue=0\relax
       \ifodd\i\relax
        \fill[figaccent] (\i-.123,\j-.123) rectangle (\i+.123,\j+.123);
       \else
        \fill[figink] (\i,\j) circle (2.4pt);
       \fi
     \else
       \draw[draw=black!32,fill=white,line width=.45pt] (\i,\j) circle (1.65pt);
     \fi
    }}
   \end{scope}
  }
  \draw[-{Latex[length=4.5pt]},semithick] (10.02,1.35)--(11.67,1.35)
    node[pos=.5,above] {$+\,2L$};
  \node at (8.65,-.35) {$A$};
  \node at (13.35,-.35) {$B=A'$};
 \end{tikzpicture}
 \caption{Two uses of parity for $L=\Z^2$. On the left, among even inputs
 only the edges shown give a midpoint in $(1,0)+2L$. On the right,
 $A=\{(u,v)\in L:u+v\equiv0\pmod4\}$ and $B=A+2L$. Both grids show
 residues modulo $4L$. Disks and squares mark the two classes represented
 by $(0,0)$ and $(1,-1)$ in $A/2A'$ and in $B/2L$.}
 \label{fig:matching-lift}
\end{figure}

In \cref{fig:matching-lift}(b), for example, passing from $A$ to $A'$
replaces $u+v\equiv0\pmod4$ by $u+v\equiv0\pmod2$. Both quotients in the
proof distinguish the same two parity classes.

The first three steps impose $13d$, $d$ and $d$ parity constraints.
We can accommodate all $k=15d$ at once since
$2^m\ge\Lambda\ge R^{16}$ by \eqref{eq:poisson} and our width
assumption. In a fixed basis
add to each column after the first $k$ an independent uniform binary
combination of the first $k$ columns. Let $K_*$ consist of the vectors
whose first $k$ coordinates in the new basis are even. In the original
coordinates $(u,v)$, membership means $u\equiv\mathsf S v\pmod 2$ for
a uniform $\mathsf S\in\F_2^{k\times(m-k)}$. If $v$ has nonzero parity,
this occurs with probability
$2^{-k}$. Among the remaining vectors precisely those in $2L$ qualify.
Since centered mass is maximal,
\[
 0\le F_s(K_*,0)-1,\qquad
 \E[F_s(K_*,0)-1]\le 2^k/\Lambda\le R^{-1}.
\]
By Markov's inequality, with probability at least $1-R^{-1/2}$ the
lifting lemma applies with $\eta=R^{-1/2}$.

Starting from $L_0=L$, cycle through the first $15d$ columns, doubling
the first $13d$ in step one and the next $d$ in each subsequent step.
Write $L_j$ for the resulting lattice after $j$ steps, $D_j=[L:L_j]$
and $I_j=D_{j+1}/D_j$. Thus $2L_j\subseteq L_{j+1}\subseteq L_j$,
$I_0=R^{13}$ and $I_j=R$ for $1\le j<J$.
The first three steps make one circuit and no later three make more
than one. Hence $2^{\lceil j/3\rceil}L\subseteq L_j$. The unchanged
suffix columns give $K_*\subseteq L_j+2L$. \cref{lem:lift} now
gives, simultaneously for $1\le j\le J$, all shifts $y$ and all
$w\ge 2^{\lfloor(j-1)/3\rfloor}s$,
\begin{equation}\label{eq:chain}
 D_j\rho_w(L_j+y)=(1\pm\zeta)\rho_w(L+y),
 \qquad \zeta=O(JR^{-1/2}).
\end{equation}
For the auxiliary lattices in the next section we take $d=0$, $R=1$
and $L_j=L$ throughout, so \eqref{eq:chain} holds exactly with $\zeta=0$.

\section{Constructing the Lists}\label{sec:lists}

We prove \cref{prop:list}. The averaging tree has two jobs.
In the original lattice a hit near a desired point in its parity class will
suffice. To supply the leaves we will also run the tree on a projection,
where we need individual points, including distinct points of the same
parity. We first give a bound for either use, assuming access to the leaf
distribution. We then construct that distribution by induction on the rank.

\subsection{A bound for hitting a prescribed set}\label{sec:hit}

Put $\ell=\lceil\log(2n)\rceil$, $N=2^\ell$ and $\omega=\lceil n/\ell\rceil$.
The rank currently under consideration is $m\le n$ and we use $L,C=L-t,s$
for the current lattice, translate and width. In the original call $m=n$,
$d\in\{d_-,d_+\}$ and $s$ is admissible for $d$. In a projected call $d=0$
and $a=m$. In both cases put $R=2^d$ and assume $\Phi_s(C)\le2^a$.
The depth $J$, chosen in \cref{sec:projection}, satisfies
$24\ell\le J\le24\ell^4$. Take
\[
 r_j=s2^{j/2},\qquad M=4^J,\qquad N_0=2^{m-d+\omega},\qquad
 B_0=2^{\lceil a\rceil+19d+4\omega}.
\]
Fix a chain $L=L_0\supseteq\cdots\supseteq L_J$ as in
\cref{sec:averaging} satisfying \eqref{eq:chain}. Denote
$[L:L_j]$ by $D_j$ and $[L_j:L_{j+1}]$~by~$I_j$.

Use the tree of \cref{lem:histories}, with $N_0$ independent
$D_{L_J-t,r_J}$ samples per leaf and cap $B_0$ at the root.
At a level-$j$ node pair two records when their difference is in $2L_j$
and output their average. At $j\ge1$ the key is the class modulo $2L_j$.
At the root we keep the first record on each side modulo $4L$ and pair
across the two sides modulo $2L$. Denote the resulting root list by
$\mathcal R$. A node may have many outputs, even though it keeps only
one record of each key on each side of a group.

\begin{lemma}
Fix the chain satisfying \eqref{eq:chain} and the tree parameters above,
with $\Phi_s(C)\le2^a$ and $g_s\ge16d$.\label{lem:hit} For all sufficiently large $n$,
every fixed $x\in C$ and every fixed $\mathcal E\subseteq x+2L$ satisfy
the following bound over the leaf samples and their random permutation.
\begin{equation}\label{eq:hit}
 \Pr[\mathcal R\cap\mathcal E\ne\varnothing]\ge
 \frac18\min\left\{1,\frac{R^{19}S_s(\mathcal E)}{MW_s}\right\}
      -2^{1-4\omega}.
\end{equation}
\end{lemma}

\begin{proof}
For a left root key $p+4L$, success requires the right key $2x-p+4L$,
and the right key likewise determines the only possible left key.
This verifies the matching condition of \cref{lem:histories} for
every fixed subset $\mathcal E$ of the prescribed parity class.

\emph{Choosing the prefix.}
Define positive numbers $A_j$ by $A_1=R^3/W_s$ and
$A_j=I_j W_{r_j} A_{j+1}^2$ for $0\le j<J$. Set
\[
 \psi_j=A_j S_{r_j},\qquad
 p_j=\max_{P\in C/(2L)}\psi_j(P),\qquad
 \nu_j(y)=\frac{D_j}{M}\psi_j(y)\,\mathbf 1_{\{y\in L_j-t\}}.
\]
All excesses are taken in the current $C$, including those of points
restricted to $L_j-t$. This common choice is what makes the midpoint
calculation work. We have $A_0W_s=R^{19}$ and $p_1\le R^{-1}$ by
\eqref{eq:load} and $g_s\ge16d$. For $1\le j<J$, choose a class $P$ attaining
$p_{j+1}$. By \eqref{eq:cosets},
\[
 I_jp_{j+1}^2=\sum_{f\in L}\frac{\rho_{r_j}(f)}{W_{r_j}}\psi_j(P-f)
 \le p_j .
\]
As $I_j=R$ here, $p_j\le R^{-1}$ at every positive level. Applying
\eqref{eq:chain} at the leaf width gives
$\nu_J(C)\le(1+\zeta)\psi_J(C)/M\le 2^{m+1}/(RM)\le N_0$.
The law of each leaf sample is exactly $\nu_J/\nu_J(C)$. Hence at time
$t_*=\nu_J(C)/N_0$ the expected leaf counts are $\nu_J$, without having
to compute the mass of the shifted sublattice.

\emph{Propagating the counts.}
Let $\mu_j$ be the expected counting measure of potential histories at
a level-$j$ node in this prefix. We have $\mu_J=\nu_J$. Substituting
$\nu_{j+1}$ on both sides of a group, a midpoint $u-t$ with $u\in L_j$
has half-differences in $L_{j+1}-u$. Summing the products over these
differences and all $M$ groups gives
\[
 M\left(\frac{D_{j+1}A_{j+1}}M\right)^2
 S_{r_j}(u-t)\,\rho_{r_j}(L_{j+1}-u)
   =(1\pm\zeta)\nu_j(u-t).
\]
Here $r_j\ge2^{\lfloor j/3\rfloor}s$, as needed for \eqref{eq:chain}.
The recursion has nonnegative coefficients and is bilinear in the child
measures. Its accumulated factors are between
$(1-\zeta)^{2^{J-j}-1}$ and $(1+\zeta)^{2^{J-j}-1}$.
Thus $\mu_j=(1\pm o(1))\nu_j$ pointwise, since
$2^J\zeta=o(1)$ for $d=\Theta(n)$ and $\zeta=0$ for $d=0$.

\emph{Competition for a key.}
For $1\le j<J$, the mass of a key $p+2L_j$ meeting $L_{j+1}-t$, relative
to its parity class, is
\[
 \frac{S_{r_{j+1}}(p+2L_j)}{S_{r_{j+1}}(p+2L)}
 =\frac{\rho_{r_{j-1}}(p/2+L_j)}{\rho_{r_{j-1}}(p/2+L)}
 \le\frac{1+\zeta}{D_j}.
\]
The width here is $r_{j+1}/2=r_{j-1}$, which is still large enough for
\eqref{eq:chain}. Multiplying by $D_{j+1}p_{j+1}/M$ bounds the load up
to a $1+o(1)$ factor. At the root \eqref{eq:cosets} with $K=2L$ gives
at most $(1+o(1))R^{16}W_{s/2}/(MW_s)$. Thus every $\delta_j$ in
\cref{lem:histories} is at most $2/M$ and $\delta\le2^{J+2}/M=o(1)$.

Finally, putting $a_*=\nu_0(\mathcal E)=R^{19}S_s(\mathcal E)/(MW_s)$,
we have
\[
 \mu_0(\mathcal E)\ge a_*/2 \qquad\text{and}\qquad
 \mu_0(C)\le2R^{19}\Phi_s(C)/M .
\]
The lemma gives at least
$\tfrac12 a_* /(2+a_*)-\mu_0(C)/B_0$, which implies \eqref{eq:hit}.
\end{proof}

\begin{samepage}
\begin{corollary}[Single-tree success probabilities]\label{cor:tree-hits}
Fix $x\in C$ in the setting of \cref{lem:hit}, with $24\ell\le J\le24\ell^4$.
For all sufficiently large $n$, the following bounds hold over the leaf
samples and their uniform random order.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.9em]
 \item \emph{Original lattice.} Suppose $m=n$, $d>0$ with $d=\Theta(n)$,
 $16d\le g_s\le17d$ and $E_s(x)\le d$. For any fixed chain satisfying
 \eqref{eq:chain}, we have
 \[
 \Pr[\mathcal R\cap\mathcal E_x\ne\varnothing]\ge 1/16,\qquad
 \mathcal E_x=\{x+2z:z\in L,\ Q_s(z)\le19d/3\}.
 \]
 \item \emph{Projection.} Suppose $d=0$, $a=m$ and $L_j=L$ at every
 level. If $\log W_s=O(n/\ell^2)$ and $E_s(x)\le1$, then
 \[
                      \Pr[x\in\mathcal R]\ge 2^{-\omega}/16 .
 \]
\end{enumerate}
\end{corollary}
\end{samepage}
\begin{proof}
Put $R=2^d$ and $M=4^J$. In the first case \eqref{eq:neighborhood}
with $G=16$ gives
\[
 \frac{R^{19}S_s(\mathcal E_x)}{MW_s}
 \ge \frac{R^{18} W_{s/2}}{4MW_s}
 \ge \frac{R}{4M}\longrightarrow\infty .
\]
The last inequality uses the upper bound $g_s\le17d$.
In the second case $R=1$ and $S_s(x)\ge1/2$. The corresponding ratio
for $\{x\}$ is at least $1/(2MW_s)\ge2^{-\omega}$, since
$\log(2MW_s)=O(\ell^4+n/\ell^2)=o(\omega)$. Both claims now follow
from \eqref{eq:hit} after subtracting $2^{1-4\omega}$.
\end{proof}

\subsection{Supplying the leaves from one projection}\label{sec:projection}

The width at the leaves is $q=s2^{J/2}$. In directions much shorter than
$q$ we can sample one coordinate at a time. We choose $J$ so that after
removing these directions the remaining lattice has little Gaussian mass
even at a substantially larger width. A \emph{single} list in this projection
will then supply all the leaf samples, across all trees in the call.

\paragraph{The basis and the widths.}
Apply the length guarantee of \cref{thm:gdd} in successive orthogonal
projections. At each step divide out any common factor of the coefficients
and extend the resulting primitive vector to a basis. This gives a
$2$-approximate Hermite--Korkine--Zolotarev (HKZ) basis. More precisely, the length
$g_i^*=\norm{b_i^*}$ of its $i$th Gram--Schmidt vector is at most twice the
first minimum of the lattice projected orthogonally to the first $i-1$
columns. Size reduction preserves these lengths. At each step take the shortest
nonzero vector among the independently repeated answers and the nonzero
projections of the original columns. This bounds the chosen length even
on failure. With $O(L_*^2)$ repetitions the probability of
any failure is $\exp(-\Omega(L_*^2))$. Every suffix projection
inherits the same basis guarantee.

For the original lattice choose positive rational bounds $r_{\min}\le\lambda_1(L)$
and $B_*$ at least the largest input column length, with
$\log(B_*/r_{\min})=\poly(\bits)$. For example, for a rational left inverse $A$
of the basis take $r_{\min}=1/(1+\norm A_{\mathrm F}^2)$ using the Frobenius
norm. Starting at $r_{\min}/n^3$,
multiply by $1+1/(2n)$ until reaching $2n^3B_*$. At the first width,
packing balls of radius $r_{\min}/2$ gives $W_s=1+o(1)$. At the last,
one-dimensional Poisson summation along the input basis gives
$g_s=n-o(1)$, as in \eqref{eq:fiber} below. By \cref{lem:center}
and \eqref{eq:poisson},
\[
             0\le g_v-g_w\le n\log(v/w)\qquad(v\ge w).
\]
The increment per step is less than one. The first grid points crossing
$16d_-$ and $16d_+$ therefore give an admissible pair.

\paragraph{Choosing a projection.}
In the current rank $m$, let $k(r)$ be the longest prefix length for which
$g_i^*\le2r$ throughout the prefix. If a suffix remains, its projection has
first minimum greater~than~$r$. All lattice vectors of length at most $r$
therefore belong to the prefix lattice. In the original call check that
$k(ns)\ge16d$ before shearing, and abandon the call if the check fails.
An admissible width always passes for large $n$. Indeed, outside the ball
of radius $ns$ the mass is at most
$e^{-\pi n^2/2}W_{\sqrt2s}\le e^{-\pi n^2/2}2^{m/2}W_s$.
Writing $K$ for the prefix lattice at $ns$, we obtain
\[
 2^{16d}\le W_s/W_{s/2}\le(1+o(1))\rho_s(K)/\rho_{s/2}(K)
                  \le(1+o(1))2^{k(ns)}.
\]

Try $J=24\ell i$ for $1\le i\le\ell^3$. For each choice put
\[
 q=sN^{12i},\qquad r=q/N^4,\qquad w=N^2q,
\]
and let $P$ be the projection of $L$ orthogonal to the first $k(r)$ columns.
The intervals $(r,nw]$ for different choices are disjoint. Choose the one
minimizing $k(nw)-k(r)$, which is then at most $n/\ell^3$. All points of
$P$ of length at most $nw$ lie in a subspace of at most this dimension,
and distinct ones are more than $r$ apart. Packing balls of radius $r/2$
and using the preceding tail estimate gives
\[
 \rho_w(P)\le2(1+2nw/r)^{k(nw)-k(r)},\qquad
                 \log\rho_w(P)=O(n/\ell^2).
\]
If $P\ne\{0\}$ set $s'=\max\{w,g^*_{k(r)+1}/(4n)\}$. When $s'>w$, the
first minimum of $P$ is at least $2ns'$, so the same tail estimate gives
$\rho_{s'}(P)\le2$. This extra choice of width guarantees progress even
across a large gap in the Gram--Schmidt lengths. The next prefix threshold
is at least $N^8s'$, so it removes at least one more column.

Let $\Pi$ be the projection onto the span of $P$. When $P\ne\{0\}$,
recursively construct the complete~set
\[
            \mathcal T=\N_{n^3q^2}(P-\Pi t)
\]
with width $s'$, $d=0$ and $a=\rank P$. Its required points have
$E_{s'}\le\kappa n^3q^2/(s')^2\le1$, with excess now taken in $P-\Pi t$.
Thus \cref{cor:tree-hits}(ii) applies. If $P=\{0\}$
take $\mathcal T=\{0\}$. All the shear and doubling operations of
\cref{sec:averaging} change only components in the removed prefix,
since $k(r)\ge k(ns)\ge16d$. Thus $\Pi L_J=P$ for every shear, and the
same $\mathcal T$ serves every tree.

\paragraph{Sampling one leaf.}
Draw $p\in\mathcal T$ with weight $\rho_q(p)$, lift it to $L_J-t$, and
complete the prefix in reverse order using one-dimensional Gaussians.
To verify the law, let $e_i^*$ be the orthogonalized prefix vectors in
the leaf basis. The shear right-multiplies the basis by a unit upper
triangular matrix, so every Gram--Schmidt vector is unchanged.
Only the first $15d$ columns are doubled, each at most $J/3$ times.
Their original Gram--Schmidt lengths are at most $2ns$ by the prefix
check. The other prefix lengths are at most $2r$, so
$\norm{e_i^*}\le\max\{2ns\,2^{J/3},2r\}\le q/n^2$.
Given the suffix, the coordinate along $e_i^*$ has the form $k-c_i$
in units of $e_i^*$, with $k\in\Z$ and a determined real center $c_i$.
Its normalizer is, uniformly in the center,
\begin{equation}\label{eq:fiber}
 G_i(c_i)=\sum_{k\in\Z}\exp\big(-\pi(k-c_i)^2\norm{e_i^*}^2/q^2\big)
      =\frac q{\norm{e_i^*}}\big(1\pm e^{-\Omega(n^4)}\big)
\end{equation}
by Poisson summation. Thus the probability of $y$ with $\Pi y=p$ equals
\[
 \frac{\rho_q(p)}{\rho_q(\mathcal T)}
       \frac{\rho_q(y-p)}{\prod_i G_i(c_i)}.
\]
The numerator is $\rho_q(y)$ and the product is essentially independent
of the chosen suffix. If $P=\{0\}$ no projected mass is omitted. Otherwise the omitted fraction
is at most $2^{-\kappa n^3/2}2^{\rank P}\rho_{s'}(P)$. Indeed, on omitted points
$S_q\le 2^{-\kappa n^3/2}S_{\sqrt2q}$, and
$S_{\sqrt2q}\le S_{s'}$ in this translate, whose total $S_q$-mass is at
least one. This proves a total variation error $2^{-\Omega(n^3)}$ per
draw. The same error allowance suffices for the finite draws and the
one-dimensional samplers~\cite[Appendices~C.1.6--C.1.7]{GDD}. With fresh coins and
one correct table, the loss for an entire tree, including its random
permutation, is still $2^{-\Omega(n^3)}$, since it uses
$(2M)^J N_0=2^{m-d+o(n)}$ samples.

\subsection{Correcting a hit within its parity class}\label{sec:net}

We return to the original lattice, so $d>0$. For $x\in\tfrac32\V$ and
$z\in L$ the Voronoi inequalities give
\begin{equation}\label{eq:seven}
    \norm z^2\le\norm{x+2z}^2-\norm x^2\le7\norm z^2 .
\end{equation}
In particular $x$ is the unique shortest point of its parity class.
Suppose we have a set of moves $\mathcal M_d\subset L$ containing zero,
such that every $z\in L$ with $Q_s(z)\le8d$ admits $a'\in\mathcal M_d$
with $\norm{z-a'}\le\norm z/5$. Given $y=x+2z$ in $\mathcal E_x$, choose
a shortest point $y'=x+2z'$ in $y-2\mathcal M_d$. By \eqref{eq:seven},
\[
 \norm{z'}^2\le\norm{y'}^2-\norm x^2
       \le\norm{x+2(z-a')}^2-\norm x^2
       \le 7\norm{z-a'}^2\le\tfrac7{25}\norm z^2 .
\]
The rule uses only $y$ and the moves. Stop whenever the length no longer
strictly decreases. After $j$ steps with $(7/25)^j\,8ds^2<r_{\min}^2$, every
hit in $\mathcal E_x$ must have reached $x$, since every nonzero error has
length at least $r_{\min}$. We take the least such $j$, which is polynomial in
the input length, and discard any record that can still be shortened then.

We also need control over the records that did not start near an intended
point. Suppose a stopping point $y\in\N_\Delta(C)$ lies outside $3\V$.
Take a shortest $z\in L$ violating $2\ip yz\le3\norm z^2$. Since
$y-z\in C$, we have $3\norm z^2<2\ip yz\le\norm z^2+\Delta$, so
$Q_s(z)<d/2$. Choose a move $a'$ as above. At a stopping point
$2\ip{y}{a'}\le 2\norm{a'}^2$ (since $\norm{y-2a'}^2\ge\norm y^2$).
Minimality of $z$ gives $2\ip{y}{z-a'}\le3\norm{z-a'}^2$ for the shorter
vector $z-a'$. Thus
\[
 2\ip yz\le 2\norm{a'}^2+3\norm{z-a'}^2
 \le \big(2(6/5)^2+3(1/5)^2\big)\norm z^2=3\norm z^2,
\]
a contradiction. This explains the relative accuracy $1/5$. It is the
largest $\delta$ for which $2(1+\delta)^2+3\delta^2\le3$.

\paragraph{A relative-error net shared by all translates.}
For every grid point $s$ take the scales $\sigma=s,s/2,s/4,\ldots$,
stopping when $r_{\min}^2/\sigma^2\ge8d$. For each nonzero $z$ requiring
coverage some scale satisfies $8d\le Q_\sigma(z)\le32d$. At this scale
put $r=\sigma/16$. For admissible $s$ the monotonicity of $g$ gives
$W_\sigma/W_r\le R^{68}$, and the part of $W_r$ with $Q_r(f)>40d$
has mass at most $R^{-20}W_{\sqrt2r}\le R^{-3}W_r$.
Every remaining $f$ satisfies
\[
       \norm f\le\norm z/5,\qquad Q_\sigma(z+f)\le64d+Q_r(f).
\]
Translating this mass by $z$ shows that $D_{L,\sigma}$ assigns probability
at least $\tfrac12 R^{-64}W_r/W_\sigma\ge\tfrac12 R^{-132}$ to the ball
of radius $\norm z/5$ around $z$. Since $0.42+137\gamma<1$, we have
$132d\le132d_+\le132\gamma n<n$ with linear slack. Thus
$2^{-n-8}=o(R^{-132}/8)$, and the event bound following
\cref{thm:gdd} gives actual probability at least
$R^{-132}/8-2^{-n-8}\ge R^{-132}/16$ for large $n$.

Take $R^{136}$ times a sufficiently large polynomial in $n+\bits$
independent samples per scale. Discard vectors longer than $4n\sigma$,
which are outside all the balls requiring coverage at that scale, and
combine the remaining vectors with zero into $\mathcal M_d$. The logarithm
of the number of required centers is
polynomial in the input length by packing at radius $r_{\min}/2$. A union bound
gives simultaneous coverage for all admissible widths with the stated
preprocessing probability. Extra moves from other widths can only improve
the comparison with $a'$. The two sets of moves and the basis together
cost $\lesssimstar 2^{0.42n+136d_+}$.

\subsection{From one hit to a list}\label{sec:amplification}

Here is the order of computation implicit in the proof. First determine
the chain of projections down to rank zero. Then, working upwards, at
each rank build one list using the completed list in the next projection.
At a projected rank retain distinct points. At the original rank correct
the root records as above and retain a shortest point of each parity.
In either case keep only the records whose squared lengths are within
the requested tolerance of the smallest squared length seen at that rank.
On success the true minimum is present, so this filter uses exactly the
desired threshold.

In the original call run
$O(L_*^2)$ independent trees, each with a fresh shear. The probability of
satisfying \eqref{eq:chain} is at least $1-R^{-1/2}$, so by
\cref{cor:tree-hits}(i) the probability of hitting a prescribed
$\mathcal E_x$ remains bounded below by a constant.
In a projected call run $O(2^\omega L_*^2)$ independent trees. Conditional
on a correct child list, the child set is uniquely determined. The sampling
loss in \cref{sec:projection} can therefore be deducted from the
single-tree probability before amplification.

For the original call, each class containing a point $y$ with $E_s(y)\le d$
has $S_s$-mass at least $R^{-1}W_{s/2}$ by pairing $y+2z$ with $y-2z$.
There are at most $2^a R W_s/W_{s/2}\le2^{a+18d}$ such classes. Each contains
at most one required point of $\tfrac32\V$ by \eqref{eq:seven}.
For a projected call, each required point has $S_s$-weight at least $1/2$,
so there are at most $2^{m+1}W_s\le2^{m+\omega+1}$ of them. A union bound
over these points and then over the at most $n$ ranks bounds the failure
probability by $\exp(-\Omega(L_*^2))$. On this event of simultaneous
coverage the correction and stopping arguments prove \eqref{eq:sandwich}.

For the time bound, each input slot triggers at most $J$ operations along
a path, apart from the root outputs. At the root index records by both
their fine and coarse classes, so that a scan visits only pairs it emits.
The projected distribution is tabulated once for sampling by cumulative
weight. At each projected rank the input and output caps, including all
trees, cost $\lesssimstar 2^m$. The first projection removes at least $16d$
directions. Since the child lists are shared, the costs of the ranks add.
At the original rank we read $\lesssimstar 2^{n-d}$ samples and process
$\lesssimstar 2^{a+19d}$ root outputs at cost $\lesssimstar 2^{136d}$ each.
This gives \eqref{eq:list-cost}. All caps, including the final length test
after filtering, are enforced even on inadmissible calls. This completes
the proof of \cref{prop:list}.

\section{Choice of Parameters and Running Time}\label{sec:parameters}

We first prove \cref{thm:main}. Larger blocks increase the triangle saving
but cost more to pad. Since $\tfrac12\log 3<1$, we can fix $\tau$
independently of the triangle saving and then choose $\gamma$ small
enough. Take
\[
 p=0.59,\qquad\lambda=0.60,\qquad\tau=0.10,\qquad
 \theta=0.001,\qquad(\alpha,\beta,\gamma)=(10^{-15},10^{-10},10^{-5}).
\]
The inequalities below follow from $\kappa<5$ and $\log 3<1.585$.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Cost or condition & Sufficient inequalities\\
\midrule
Widths and preprocessing & $17\gamma<1,\quad 0.42+137\gamma<1$\\
Direct search & $156\alpha<\beta$\\
Trying parity differences & $\alpha+\beta<\gamma,\quad\beta<p-\log(3/2)$\\
Two component lists & $\kappa\beta<\gamma,\quad p+18\gamma<\lambda,\quad p+156\gamma<1$\\
Short differences & $180\kappa\beta+102\alpha<\gamma$\\
Block size and padding & $\lambda+\tau+\gamma<1,\quad\tfrac12\log 3+2\tau+2\gamma<1$\\
Triangle search & $6\gamma<\theta\tau$\\
\bottomrule
\end{tabular}
\end{center}
In particular, both rectangle exponents $1+5\gamma-\theta\tau$ and
$\tfrac12\log 3+\gamma+2\tau$ are below $1-\gamma$. Rounding changes
the exponents by $O(1)$ in total.

Fix a successful preprocessing outcome and one admissible width pair.
The direct case succeeds except with probability $\exp(-\Omega(L_*^2))$.
Otherwise, each trial draws a usable label with probability at least
$2^{-b}/4$. Given such a label, both lists satisfy \cref{prop:list}
except with probability $\exp(-\Omega(L_*^2))$, and on correct lists
the search succeeds with probability at least $1/4$ by \cref{prop:search}.
With fresh coins each trial thus succeeds with probability $\Omega(2^{-b})$
even after conditioning on earlier failures. The probability that all trials miss is at most
$\exp(-\Omega(L_*^2))$. Other width pairs cannot spoil a verified
optimum. Including preprocessing gives success at least $2/3$ for large $n$.

Enforce all caps on every grid pair. Allow $2^{n-d_++\omega}\poly(\bits)$
time per orientation in \cref{sec:search}, exceeding sixteen times the
expected cost of the favorable orientation for large $n$. On every execution,
\[
 T_{\rm total}\lesssimstar 2^{0.42n+136d_+}
             +2^{n-d_-}+2^{n-b+155d_-}+2^{b+n-d_+}
 \ \lesssimstar\ 2^{(1-\alpha)n}.
\]
The same bound covers bit space since each step touches a bounded
number of words. Standard fixed-dimensional enumeration covers the
remaining ranks. This proves \cref{thm:main} with $\varepsilon=\alpha$.

\begin{proof}[Proof of \cref{thm:transfer}]
To obtain centered samples from SVP, use the reduction of
Stephens-Davidowitz~\cite{SD} as corrected by Gao, Han and
Hu~\cite[Theorem~12.6]{GDD}. Run it at precision $f+1$ for $f=n+8$.
It uses polynomial work and makes at most $Q$ queries for some
polynomial $Q$. All queries preserve rank and have polynomial bit length.
Repeat SVP independently $O(f+\log(2+Q))$ times per query,
keeping the shortest verified nonzero answer with a shortest basis
column as a fallback. A basis column bounds the optimum length and a common
denominator clears the basis, so all shortest vectors have polynomial
encoding length in reduced coordinates. Reject malformed or overlong
replies. Check queries before calling SVP and enforce the polynomial
caps, returning zero on failure.

After amplification the probability of any incorrect SVP answer is at most $2^{-f-1}$ by a union
bound up to the first error. Fix the reply coins and replace incorrect
replies by shortest vectors for the analysis. This gives a causal exact
oracle even with ties. The runs agree until the first error. Adding the
sampling error $2^{-f-1}$ gives total error at most $2^{-f}$. The comparison in
\cref{sec:preliminaries} gives the same event bound as before. Both
preprocessing primitives now have time exponent $\rho$.

\emph{Triangle search.}
\Cref{lem:triangle} uses only weights bounded by $P^{11}$ in absolute
value. Amplify each decision by majority with fresh coins. With
$O(\log(2+b_{\rm enc}))$ repetitions per decision, a union bound over the
$O(b_{\rm enc})$ adaptive queries in the designated block gives error at most $1/32$.
Compare verified candidates at their true lengths. The search still
succeeds with probability at least $9/32-1/32=1/4$. The block cost is
$O(T^{3-\theta}\poly(\bits))$ for any $0<\theta<\min\{1,\delta\}$.

\emph{Exponent saving.} Keep $p,\lambda,\tau$ as above and put
\[
 A=\max\left\{\frac{1}{1000\delta},\frac{137}{10^5(1-\rho)}\right\},
 \qquad k=\lfloor A\rfloor+1,\qquad
 (\theta,\gamma,\beta,\alpha)=\frac1k(10^{-3},10^{-5},10^{-10},10^{-15}).
\]
Then $\theta<\min\{1,\delta\}$ and $\rho+137\gamma<1$. All other
inequalities in the table hold for every $k\ge1$. Replacing $0.42$ by $\rho$ in
the time and space bounds therefore permits $\varepsilon=\alpha$.
Since $k\le2\max\{1,A\}\le 2/\min\{1-\rho,\delta\}$, we have
\[
         \varepsilon=\frac{10^{-15}}{k}\ge5\cdot10^{-16}\min\{1-\rho,\delta\}.
         \qedhere
\]
\end{proof}

\paragraph{Expected running times.}
For fixed algorithms with expected time bounds, halve both exponent
savings and choose computable upper bounds on the expectations at the
weaker rates. A cutoff at twelve times each bound leaves success
probability at least $7/12$ by Markov's inequality. Independent repetition
with shortest verified selection or majority restores $2/3$, preserving
the linear dependence in \cref{thm:transfer}.

\phantomsection
\pdfbookmark[1]{References}{refs}

\end{document}